\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newtheorem{lemmaA}{Lemma}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryA}{Corollary A}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\V}{\mathcal{V}}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\id}{id}

\title[Two-piece dissections of regular polygons into rectangles]{No two-piece dissection of a regular hexagon into a rectangle, and the same for every regular $n$-gon with $n\ge5$}
\author{Kish.}
\date{November 29, 2026}

\begin{document}

\begin{abstract}
Sloane and Theobald asked for a proof that no two-piece dissection of a regular hexagon into a
rectangle exists. We prove this in a strong form. Let the hexagon $H$ be split into two sets $P$ and
$Q$, each the closure of its interior with polygonal boundary; neither needs to be connected. Suppose
$P$ and $Q$ are moved by one isometry each, reflections allowed. Then the images never tile a
rectangle. Hence $r(6)=3$ (OEIS A362939) for polygonal pieces, bow-tie pieces included; this case,
and the octagon theorem below, are formally verified in Lean~4. The proof uses only the angles $2\pi/3$ and $\pi/2$. The vertex matching
diagram of Demaine, Kamata and Uehara forces the corners of $H$ into groups of three, by a congruence
modulo $\pi/2$. Each group must lie in one orbit of the isometry $\sigma=h^{-1}g$ relating the two
motions, and each of the four kinds of plane isometry leads to a contradiction. The same method gives
$r(n)\ge 3$ for every regular $n$-gon with $n\ge 5$, $n\neq 8$, for the same class of polygonal
pieces. For the octagon
the congruence only groups the corners in pairs; adding a parity count of rectangle corners, the
British flag theorem and an argument that an orbit walks along an arc in equal steps, we prove the
octagon case for these pieces as well. Hence, for polygonal pieces (pinched or disconnected pieces
allowed), $r(n)\ge3$ for every $n\ge5$ and $r(8)\in\{3,4\}$. For pieces bounded by finitely many
$C^1$ arcs we only sketch, in remarks, why the argument should extend; this case is not proved here.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{$k$-piece dissection} of a polygon $D$ into a polygon $E$ cuts $D$ into $k$ pieces and
rearranges them by isometries into $E$. Let $r(n)$ be the least $k$ for which the regular $n$-gon has
a $k$-piece dissection into some rectangle. Sloane and Theobald \cite{ST} give $r(6)\le 3$ and write:
``Surely it should be possible to prove that no two-piece dissection of a regular hexagon into a
rectangle is possible?'' Demaine, Kamata and Uehara \cite{DKU} proved the analogous lower bound for the
equilateral triangle and the square: Dudeney's 4-piece dissection cannot be improved to 3 pieces.
Their main tool is the \emph{vertex matching diagram}, a bipartite graph that joins the position of
each corner of each piece in the source to its position in the target.

Two features make the two-piece case special, and we use both.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Angles modulo $\pi/2$.} All target angles ($\pi/2$, $\pi$, $2\pi$) are multiples of
  $\pi/2$, while a hexagon corner is $2\pi/3$. Angle balance in each component of the diagram forces
  the number of hexagon corners in it to be divisible by $3$ (Lemma~\ref{lem:balance}; compare
  \cite[Lemma~18]{DKU}).
\item \emph{Only two motions.} If the pieces move by $g$ and $h$, two source points that are adjacent
  in the diagram differ by $\sigma=h^{-1}g$ (Lemma~\ref{lem:orbit}), so each component lives in a
  single $\sigma$-orbit. With three or more pieces this fails, consistent with $r(6)\le 3$.
\end{enumerate}
For a regular $n$-gon the same congruence groups the corners into sets whose size is divisible by
$m=n/\gcd(n,4)$, and this settles every $n\ge5$ except $n=8$ (\S\ref{sec:ngon}). For $n=8$ we have
$m=2$, and a pair of corners fits into an orbit of every kind of isometry. Section~\ref{sec:oct}
closes this case with three further ingredients: a parity count of the rectangle corners in each
component of the diagram, the British flag theorem applied to the distances from a rotation centre,
and the observation that an orbit inside the octagon must advance along an arc in equal steps.
Together, $r(n)\ge3$ for every $n\ge5$ with pieces of the class of \S\ref{sec:setting}, that is,
polygonal pieces, not necessarily connected (Corollary~\ref{cor:all}).

\subsection*{On the definition of a piece}
DKU \cite[\S2]{DKU} write: ``We define a polygon to be a connected region in the plane of finite area
bounded by finitely many line segments. (This definition does not require polygons to be simple,
although we will show in Lemma 16 that our main proof can consider just simple polygons.)'' Their
Lemma~16 treats holes and slits; pinch points are not discussed. In the hinged-dissection literature
\cite[\S2]{AACDDK}, ``A hinged figure $F$ is a finite collection of simple, oriented polygons (the
links) hinged together at rotatable joints at the links' vertices''; pieces are simple polygons, and a
point contact joins two different pieces. Sloane and Theobald \cite{ST} state only that ``the pieces may
be turned over and the cuts must be simple curves''; their definition therefore allows curved cuts.
Our theorems assume no connectivity, so for pieces with polygonal boundary they hold under each of these
readings. Curved cuts are treated only informally (Remarks~\ref{rem:curved} and~\ref{rem:octcurved}),
so our lower bounds on $r(n)$ are lower bounds over dissections into polygonal pieces. The upper bounds we quote,
$r(5)\le4$, $r(6)\le3$, $r(8)\le4$ and $r(10)\le4$ \cite[Figs.~3, 11, 21, 28]{ST}, are dissections into
polygonal pieces. Sloane and Theobald themselves ``know of no theorem which will guarantee that
polygonal cuts are sufficient to achieve $s(n)$ or $r(n)$'' \cite[\S13]{ST}.

\medskip\noindent\emph{How this proof was found.} The argument was developed and written with extensive use of the AI system Claude (Anthropic): candidate proofs were generated, then checked by separate review passes, and parts of the case analysis were checked numerically by computer. The main theorem for polygonal pieces (each piece a finite union of convex polygons; any regular hexagon and any rectangle, reflections allowed, no connectivity assumed) has been formally verified in Lean~4 with Mathlib, with no \texttt{sorry} and no axioms beyond the standard ones (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The octagon theorem (Theorem~\ref{thm:oct}: any regular octagon, any rectangle, polygonal pieces that may be pinched or disconnected, reflections allowed) has also been formally verified in Lean~4, with the same standard axioms only; there the finite case tables are checked by the kernel and the distance condition of \S\ref{sec:oct} is proved from polynomial identities. The formal verification covers $n=6$ and $n=8$ with polygonal pieces. It does not cover curved pieces (\S\ref{sec:curved}) or the other regular polygons of \S\ref{sec:ngon}, where Lemmas~\ref{lem:local}--\ref{lem:sym} are used with their short paper proofs.

\section{Setting, germs and the super-link diagram}\label{sec:setting}

\begin{definition}[Setting]
$D$ (source) and $E$ (target) are convex polygons with $|D|=|E|$. The sets $P,Q\subset\R^2$ are compact,
each the closure of its interior, with boundary a finite union of segments. They are placed so that
$D=P\cup Q$ with disjoint interiors, and isometries $g,h$ (reflections allowed) give $E=gP\cup hQ$, again
with disjoint interiors. Put $\sigma:=h^{-1}g$. If $\sigma=\id$ then $E=g(D)$.
\end{definition}

\begin{definition}[Germs, singular points]
For $q\in\partial K$, $K\in\{P,Q\}$, and small $\varepsilon>0$, the set $K\cap B(q,\varepsilon)$ is a
finite union of closed circular sectors with apex $q$; let $\theta_K(q)\in(0,2\pi)$ be their total
angle. The point $q$ is a \emph{singular point} of $K$ unless this germ is a single closed half-disk.
Every corner of $K$ is singular, and so is every pinch point, whatever its total angle. Singularity
and $\theta$ are invariant under isometries.
\end{definition}

\begin{definition}[Super-link diagram]
The \emph{nodes} of $\V$ are the points of $D$ and the points of $E$ at which some piece is singular.
Each singular point $q$ of $P$ gives one \emph{link} from the $D$-node $q$ to the $E$-node $g(q)$, with
angle $\theta_P(q)$; each singular point $q$ of $Q$ gives one link from $q$ to $h(q)$, with angle
$\theta_Q(q)$. (All sectors of $P$ at a pinch point form one link; they reach the same pair of nodes
because $P$ moves by one isometry.) The \emph{weight} $\omega(u)$ of a node is the angle of the
ambient polygon at $u$: $2\pi$ in the interior, $\pi$ on a side, the corner angle at a corner.
\end{definition}

\begin{lemma}[Local structure]\label{lem:local}
Let $u$ be a node of $D$ (or of $E$). Every piece present at $u$ is singular there. Hence $\omega(u)$
equals the sum of the angles of the links at $u$, $u$ has degree at most $2$, and every corner of $D$
and of $E$ is a node.
\end{lemma}

\begin{proof}
Suppose $P$ is present at $u$ and its germ is a closed half-disk $B^+$. If $u\in\interior D$, the
complementary open half-disk lies in $D\setminus\interior P\subset Q$; since $Q=\cl(\interior Q)$ and
$\interior Q\cap\interior P=\emptyset$, the germ of $Q$ is exactly the complementary closed half-disk.
So $Q$ is not singular either, and $u$ is not a node. If $u$ lies in the relative interior of a side,
$B^+$ is the whole germ of $D$; so $\interior Q$ stays away from $u$, hence $u\notin Q$, and again $u$
is not a node. At a corner every germ has angle at most the corner angle, which is $<\pi$; so every
piece present is singular, and the corner is a node because some piece is present. The weight
identity holds because the germs of the pieces present tile the germ of the ambient polygon. Each
piece contributes at most one link at $u$.
\end{proof}

\section{Three lemmas}

\begin{lemma}[Balance; mod $3$]\label{lem:balance}
For every connected component $C$ of $\V$,
\begin{equation}\label{eq:balance}
\sum_{D\text{-nodes } u\in C}\omega(u)\;=\;\sum_{\text{links in } C}\text{angle}\;=\;\sum_{E\text{-nodes } w\in C}\omega(w).
\end{equation}
If $D=H$ is a regular hexagon and $E=R$ a rectangle, then $C$ contains $0$, $3$ or $6$ corners of $H$.
\end{lemma}

\begin{proof}
\eqref{eq:balance} follows from Lemma~\ref{lem:local}, since each link has one end on each side. On
the $H$ side, $\omega=2\pi/3$ at the $k$ corners of $H$ in $C$ and $\omega\in\{\pi,2\pi\}$ elsewhere; on
the $R$ side $\omega\in\{\pi/2,\pi,2\pi\}$. So $2\pi k/3\in(\pi/2)\Z$, i.e.\ $4k/3\in\Z$, so $3\mid k$.
\end{proof}

\begin{lemma}[Orbit lemma]\label{lem:orbit}
If two distinct $D$-nodes $u,v$ are linked to a common $E$-node, then $v=\sigma^{\pm1}(u)$. Hence the
$D$-nodes of a component of $\V$ lie in one orbit $\{\sigma^i u: i\in\Z\}$.
\end{lemma}

\begin{proof}
An $E$-node $w$ carries at most the link of $P$ from $g^{-1}w$ and the link of $Q$ from
$h^{-1}w=\sigma(g^{-1}w)$. $D$-nodes are joined to each other only through $E$-nodes.
\end{proof}

\begin{lemma}\label{lem:sym}
If $\sigma(D)=D$, then $E$ is congruent to $D$.
\end{lemma}

\begin{proof}
$h^{-1}E=\sigma P\cup Q$, where $\sigma P$ and $Q$ lie in $\sigma D=D$, have disjoint interiors, and
have total area $|D|$. So $D\setminus(\sigma P\cup Q)$ is relatively open in $D$ and null; a nonempty
relatively open subset of a convex body has positive area, so the set is empty and $h^{-1}E=D$.
\end{proof}

\section{Main theorem}

\begin{theorem}\label{thm:main}
Let $H$ be a regular hexagon and $R$ a rectangle. There are no $P,Q,g,h$ as in \S\ref{sec:setting} with
$D=H$ and $E=R$. In particular $H$ has no two-piece dissection into a rectangle, whether pieces are
required to be simple polygons, connected sets with pinch points, or not even connected; flipping is
allowed.
\end{theorem}

\begin{proof}
$\sigma\ne\id$, since otherwise $R=g(H)$. By Lemma~\ref{lem:local} the six corners of $H$ are nodes, by
Lemma~\ref{lem:balance} some component $C$ contains $k\in\{3,6\}$ of them, and by Lemma~\ref{lem:orbit}
they lie in one $\sigma$-orbit. We consider the kind of $\sigma$.

\emph{Translation.} An orbit lies on a line, but no three vertices of $H$ are collinear.

\emph{Reflection.} $\sigma^2=\id$, so an orbit has at most two points.

\emph{Rotation about $c$ by $\varphi\neq0$.} An orbit lies on a circle centred at $c$. The circle through
three vertices of $H$ is the circumcircle, so $c=O$, the centre of $H$. Every $H$-node of $C$ then lies
on the circumcircle and in $H$, hence is a vertex. Since $C$ is connected with at least three $H$-nodes,
some $R$-node of $C$ has two $H$-neighbours $u$ and $\sigma u$ (Lemma~\ref{lem:orbit}); they are distinct
since $\sigma$ fixes only $O$. Both are vertices, so $\varphi\in(\pi/3)\Z$ and $\sigma(H)=H$, and
Lemma~\ref{lem:sym} gives $R\cong H$.

\emph{Glide reflection with axis $\ell$ and translation $t\ne0$.} The orbit of $u$ is
$\{u+2jt\}\cup\{\rho_\ell(u)+(2j+1)t\}$, contained in the line $L$ through $u$ parallel to $\ell$ and its
mirror image $L'$. If $L=\ell$ the orbit is collinear. Otherwise each of $L,L'$ holds at most two
vertices, so $k\le4$; hence $k=3$ for every component containing corners. So there are exactly two
such components $C_1,C_2$, and $C_i$ has two corners on a line $M_i\parallel\ell$ and one on its mirror
$M_i'\neq M_i$, with the same axis $\ell$ for both. As $M_i$ holds two vertices, $\ell$ is parallel to a
chord of $H$; up to symmetry there are two cases. Take the vertices at angles $0^\circ,60^\circ,\dots$
on the unit circle.
\begin{itemize}
\item $\ell$ parallel to a side (horizontal). The vertices lie on the lines $y=\sqrt3/2$, $y=0$ and $y=-\sqrt3/2$, two on each.
  $\{M_1,M_1'\}$ and $\{M_2,M_2'\}$ are pairs of these lines symmetric about $\ell$, so they have the
  same midpoint. The three possible pairs have midpoints $\sqrt3/4,0,-\sqrt3/4$, so the two pairs
  coincide, and the two vertices on the third line lie in neither component.
\item $\ell$ parallel to a short diagonal (vertical). The vertices lie on $x=1$ (one), $x=\tfrac12$
  (two), $x=-\tfrac12$ (two), $x=-1$ (one). Since the corner sets of $C_1,C_2$ are disjoint,
  $\{M_1,M_2\}=\{x=\pm\tfrac12\}$, and the single corners are the vertices on $x=\pm1$. With
  $\ell=\{x=c\}$ we have $M_i'=2c-M_i$, so $|M_1'-M_2'|=|M_1-M_2|=1$, while the lines $x=\pm1$ are $2$
  apart.
\end{itemize}
All cases are impossible.
\end{proof}

\begin{remark}[Controls]
Known two-piece dissections are not excluded by the argument. For the triangle $B=(-1,0)$, $C=(1,0)$,
$A=(0,\sqrt3)$ cut along the altitude $AM$, with $P=AMB$ fixed and $Q=AMC$ moved onto the image of $P$
under the half-turn about the midpoint of $AB$, $\sigma$ is the glide reflection with axis
$y=\sqrt3/2$ and translation $(1,0)$, and its orbit $B\to A\to C$ contains all three corners, as the
mod-$3$ condition (corner weight $\pi/3$) requires. For hexagon $\to$ $60^\circ$-parallelogram (cut along a
long diagonal) and $60^\circ$-parallelogram $\to$ rectangle (perpendicular cut), $\sigma$ is a translation
and the corner weights impose only $3\mid(k_{60}-k_{120})$, satisfied by orbits of two corners.
\end{remark}

\section{Curved pieces (informal)}\label{sec:curved}

Everything in this paper is proved for the polygonal pieces of \S\ref{sec:setting}. This section only
sketches why the argument should extend to curved pieces; it is not a proof, and no theorem below
relies on it.

\begin{remark}[Curved pieces; a sketch, not a proof]\label{rem:curved}
Let $\partial P,\partial Q$ be finite unions of $C^1$ arcs, any two of which meet in finitely many points
or along common subarcs. Germs are then finite unions of curvilinear sectors, with angles in $[0,2\pi]$
measured between one-sided tangents. Call $q$ \emph{non-singular} for $K$ if the germ of $K$ at $q$ is
bounded by a single $C^1$ arc through $q$; otherwise $q$ is singular (cusps of angle $0$ or $2\pi$
included). Links are as before, and, following the convention of \cite{DKU} (see \S\ref{app:curved}), the
\emph{weight of a node is now the sum of its link angles}. Lemma~\ref{lem:local} should change as follows.
\begin{itemize}
\item Interior node: if $P$ is present and non-singular, bounded by a $C^1$ arc $\gamma$, the
  complementary germ is bounded by $\gamma$ too, so $u$ is not a node. Hence $\omega=2\pi$.
\item Corner: a germ inside a wedge of angle $<\pi$ cannot be bounded by one $C^1$ arc, so $\omega$ is
  the corner angle.
\item Side point: either all present pieces are singular and $\omega=\pi$, or some piece, say $P$, is
  non-singular. Then $\gamma$ is tangent to the side; if $\gamma$ is the side near $u$ the point is not a
  node, and otherwise $Q$ fills one or two cusps of angle $0$ between the side and $\gamma$, so $Q$ is
  singular, $P$ has no link, and $\omega=0$.
\end{itemize}
Granting this, every weight other than $2\pi/3$ at hexagon corners lies in $(\pi/2)\Z$, and
Lemma~\ref{lem:balance} holds with the same proof, with $\{0,\pi,2\pi\}$ in place of $\{\pi,2\pi\}$;
Lemmas~\ref{lem:orbit} and~\ref{lem:sym} and the case analysis are unchanged. To turn this into a proof
one would still have to (i) fix the regularity of the arcs (each $C^1$ up to its endpoints with nowhere
vanishing derivative, so that one-sided tangents and the angles of curvilinear sectors are defined);
(ii) state and use the same finiteness for the arcs of $g(\partial P)$, $h(\partial Q)$ and $\partial R$
inside $R$, not only for $\partial P,\partial Q$ inside $D$; and (iii) prove the curvilinear version of
Lemma~\ref{lem:local}, including that the sectors at a point tile its germ, rather than argue it case by
case as above. We expect Theorem~\ref{thm:main} to hold for such pieces, but we do not claim it.
\end{remark}

\section{Regular polygons}\label{sec:ngon}

Let $D$ be a regular $n$-gon. Its corner weight is $(n-2)\pi/n$ and all other weights lie in
$(\pi/2)\Z$, so a component with $k$ corners satisfies $(n-2)k/n\in\tfrac12\Z$, i.e.\ $n\mid 4k$; thus
$m\mid k$ with $m=n/\gcd(n,4)$. The translation, reflection and rotation cases of the proof of
Theorem~\ref{thm:main} work verbatim when $m\ge3$ (a rotation about the centre taking a vertex to a
vertex is a symmetry). In the glide case each line parallel to $\ell$ holds at most two vertices, so
$k\le4$.

\begin{corollary}\label{cor:m5}
If $m\ge5$ (that is, $n$ odd and $n\ge5$; $n\equiv2\pmod4$ and $n\ge10$; or $n\equiv0\pmod4$ and
$n\ge20$), the regular $n$-gon has no two-piece dissection into a rectangle, for pieces of the class
of \S\ref{sec:setting} (polygonal boundary, not necessarily connected).
\end{corollary}

\begin{proof}
In the glide case $m\le k\le4$.
\end{proof}

\begin{proposition}\label{prop:12}
The same holds for $n=12$.
\end{proposition}

\begin{proof}
Here $m=3$. Every corner lies in a component (Lemma~\ref{lem:local}), which then has $k\ge m=3$
corners in one $\sigma$-orbit (Lemmas~\ref{lem:balance} and~\ref{lem:orbit}, with the congruence
above), and $\sigma\ne\id$. The non-glide cases are those of the proof of Theorem~\ref{thm:main}: a
translation orbit lies on a line, which holds at most two vertices of the strictly convex $D$; a
reflection orbit has at most two points; and a rotation orbit through three vertices lies on the
circumcircle, so the centre is $O$, the $D$-nodes of the component are vertices, some $u$ and
$\sigma u\ne u$ are both vertices, $\sigma(D)=D$, and Lemma~\ref{lem:sym} gives $R\cong D$, which is
false. It remains to treat a glide reflection.

Since $3\mid k\le4$ in the glide case, each component with corners has $k=3$: two corners on a line $M$ and one on its mirror $M'$ in $\ell$.
Group the vertices into \emph{levels} (lines parallel to $\ell$ through them). Since $\ell$ is parallel to
a chord, the perpendicular bisector of that chord is a symmetry axis, so each level holds one or two
vertices, and at most two levels hold one. A vertex on level $a$ can belong only to a component with line
pair $\{a,a^*\}$, $a^*$ the mirror of $a$ in $\ell$ (and $a^*\ne a$). So the vertices on $a\cup a^*$ are
split into triples, whence $\mult(a)+\mult(a^*)=3$ and one of the two levels holds a single vertex. There
are therefore at most two such pairs, covering at most $6<12$ vertices.
\end{proof}

\begin{proposition}\label{prop:16}
The same holds for $n=16$.
\end{proposition}

\begin{proof}
Here $m=4\ge3$, and the translation, reflection and rotation cases are excluded exactly as in the
proof of Proposition~\ref{prop:12}. In the glide case each component with corners has $k=4$: two corners on $M$ and two on $M'\ne M$, both two-vertex
levels. Measure positions along $\ell$ from the symmetry axis $A\perp\ell$; the vertices on $M$ are at
$\pm a$ and those on $M'$ at $\pm b$ ($a,b>0$). In the orbit, points on $M$ sit at $s_0+(\text{even})t$
and points on $M'$ at $s_0+(\text{odd})t$. So $2a/t$ is even and $(a\pm b)/t$ are odd integers; hence
$a/t,b/t\in\Z$ with odd sum, which forces $a\ne b$ and $a/b\in\Q$. With circumradius $1$ the half-widths
are $\sin((2j-1)\pi/16)$, $j=1,\dots,4$ ($A$ through edge midpoints), or $\sin(j\pi/8)$, $j=1,\dots,4$
($A$ through two opposite vertices, whose levels hold one vertex each; $j=4$ gives half-width $1$).
Every ratio of two different half-widths in the same class is irrational: its minimal polynomial over
$\Q$ has degree $2$ or $4$ (exact computation with \texttt{sympy}).
\end{proof}

For $n=8$ ($m=2$) two corners fit in a translation orbit, and the argument above gives nothing.
Section~\ref{sec:oct} treats $n=8$ for the pieces of \S\ref{sec:setting} (Theorem~\ref{thm:oct}); for pieces with
connected interior, Corollary~A in Appendix~\ref{app} gives an independent proof.

\section{The regular octagon}\label{sec:oct}

\begin{theorem}\label{thm:oct}
Let $D$ be a regular octagon and $R$ a rectangle. There are no $P,Q,g,h$ as in \S\ref{sec:setting}
with $E=R$. In particular the regular octagon has no two-piece dissection into a rectangle, whether
the pieces are simple polygons, have pinch points, or are disconnected; flipping is allowed.
\end{theorem}

Here the pieces are polygonal, as in \S\ref{sec:setting}; for curved pieces see
Remark~\ref{rem:octcurved}, which is a sketch and not part of the theorem.

As before $\sigma=h^{-1}g\ne\id$, since otherwise $R=g(D)$. From Lemma~\ref{lem:local} we use only that
the weight of a node is the sum of its link angles, that each piece gives at most one link at a node,
and that every corner of $D$ and of $R$ is a node whose weight is the corner angle ($3\pi/4$, resp.\
$\pi/2$); for curved pieces see Remark~\ref{rem:octcurved}. A \emph{component} is a connected component
of $\V$, a bipartite graph in which a $D$-node and an $E$-node are distinct even if they coincide as
points. We take circumradius $1$ and put $s_1=\sin(\pi/8)$, $s_3=\cos(\pi/8)$, so that
$s_3/s_1=1+\sqrt2$, $s_1s_3=\sqrt2/4$, $s_3^2-s_1^2=\sqrt2/2$ and $|D|=2\sqrt2$.

\subsection{Two lemmas}

\begin{lemma}[Parity]\label{lem:parity}
Let a component $C$ contain $k$ corners of $D$ and $c$ corners of $R$. Then $k$ is even, $c$ is odd if
$k\equiv2\pmod4$, and $c$ is even if $k\equiv0\pmod4$.
\end{lemma}

\begin{proof}
By \eqref{eq:balance}, $k\cdot\frac{3\pi}{4}+(\text{other $D$-weights})=c\cdot\frac{\pi}{2}+(\text{other
$R$-weights})$, and all other weights lie in $\{\pi,2\pi\}$ (in $\{0,\pi,2\pi\}$ in the setting of
Remark~\ref{rem:curved}), hence
in $\pi\Z$. So $\frac{3k}{4}-\frac{c}{2}\in\Z$. For odd $k$, $\frac{3k}{4}\notin\frac12\Z$; for
$k\equiv2\pmod4$, $\frac{3k}{4}\in\frac12+\Z$, so $c$ is odd; for $k\equiv0\pmod4$, $c$ is even.
\end{proof}

\begin{lemma}[Components are orbit segments]\label{lem:segment}
The $D$-nodes of a component $C$ are $\{\sigma^iu:i\in I\}$ for an interval $I\subset\Z$, or a whole
finite $\sigma$-orbit.
\end{lemma}

\begin{proof}
Every $E$-node of $C$ carries a link (it is a singular point of some piece), and links join $D$-nodes
only to $E$-nodes. Since $C$ is connected, its $D$-nodes are therefore connected in the graph in which
$x\sim y$ when $x$ and $y$ are linked to a common $E$-node. By the proof of Lemma~\ref{lem:orbit}, $x$
is adjacent in this graph only to $\sigma^{\pm1}x$. A connected subset of the orbit graph (a path, or a
cycle if the orbit is finite) is an interval or the whole cycle.
\end{proof}

By Lemma~\ref{lem:local} every corner of $D$ lies in a component, which then has $k\ge1$, hence $k\ge2$
by Lemma~\ref{lem:parity}.

\subsection{Translations, reflections and rotations about the centre}

\emph{Translation by $t$.} An orbit lies on a line parallel to $t$, which holds at most two vertices; so
every component with corners has $k=2$, and its two corners differ by a nonzero integer multiple of
$t$. If $t$ is parallel to no chord, no line parallel to $t$ holds two vertices, and no pair forms. For
the chord directions not parallel to a side, only three lines hold two vertices and two vertices are
alone on their lines. So $t$ is parallel to a side, and the four pairs are the four chords in that
direction: two sides, of length $2s_1$, and two chords of length $2s_3$. Both lengths are integer
multiples of $|t|$, so $s_3/s_1=1+\sqrt2\in\Q$, a contradiction.

\emph{Reflection.} An orbit has at most two points, so the corners of a component are a pair
$\{u,\sigma u\}$ with $u\ne\sigma u$. The axis of $\sigma$ is the perpendicular bisector of $u\,\sigma u$,
a symmetry axis of $D$. So $\sigma(D)=D$, and Lemma~\ref{lem:sym} gives $R\cong D$.

\emph{Rotation about the centre $O$.} The $D$-nodes of a component with corners lie on the circumcircle
and in $D$, so they are vertices. There are at least two of them (Lemma~\ref{lem:parity}), so by
Lemma~\ref{lem:segment} some $u$ and $\sigma u\ne u$ are both vertices. Hence the angle is a multiple
of $\pi/4$, $\sigma(D)=D$, and Lemma~\ref{lem:sym} gives $R\cong D$.

\subsection{Rotation about a point other than the centre}\label{ssec:octrot}

Let $\sigma$ be the rotation about $c\ne O$ by $\psi\in(-\pi,\pi]$, $\psi\ne0$.

\emph{(a) The components.} The $D$-nodes of a component lie on one circle centred at $c$. If its
radius is $0$, the only $D$-node of the component is $c$ itself, so $k\le1$, which
Lemma~\ref{lem:parity} excludes for a component with corners (this is the case of $c$ a vertex).
Otherwise the circle has positive radius and centre $c\ne O$, so it meets the circumcircle in at most
two points. So every component with corners has $k=2$, with corners $u,u'$
equidistant from $c$; thus $c$ lies on the perpendicular bisector of $uu'$, a symmetry axis of $D$
through $O$. Two different axes meet only at $O\ne c$, so all four pairs have the same bisector $A$. A
vertex on $A$ would be its own partner, so $A$ passes through two opposite edge midpoints, and the
four pairs are the four chords perpendicular to $A$. Rotate so that $A$ is the $y$-axis; then
$c=(0,\gamma)$ with $\gamma\ne0$, and applying the reflection of the whole configuration in the
$x$-axis (a symmetry of $D$) we may assume $\gamma>0$. Chord $i$ has height $y_i$ and half-length $a_i$:
\[
\begin{array}{c|cccc}
i & 1 & 2 & 3 & 4\\\hline
y_i & s_3 & s_1 & -s_1 & -s_3\\
a_i & s_1 & s_3 & s_3 & s_1
\end{array}
\]
(chords $1$ and $4$ are the top and bottom sides). Let $C_i$ be the component of chord $i$, with ends
$u_i,u_i'$, and $\Gamma_i$ the circle about $c$ through them. Its radius satisfies
$r_i^2=a_i^2+(y_i-\gamma)^2=1+\gamma^2-2y_i\gamma$.

\emph{(b) One rectangle corner in each $C_i$.} By Lemma~\ref{lem:parity} each $C_i$ contains an odd
number of corners of $R$. There are four components $C_i$ and four corners, so each $C_i$ contains
exactly one corner $w_i$ of $R$, and every corner of $R$ lies in some $C_i$.

\emph{(c) The distance condition $\gamma^4\ge4/3$.} Every $E$-node $w$ of $C_i$ carries a link from a
$D$-node $v$ of $C_i$, so $w=g(v)=h(\sigma v)$ or $w=h(v)$; as $\sigma$ fixes $c$, $|w-h(c)|=|v-c|=r_i$.
Put $c'=h(c)$. By (b) the four corners $w_1,\dots,w_4$ of $R$ are distinct and $|w_i-c'|=r_i$, so
\emph{the multiset of squared distances from $c'$ to the corners of $R$ is exactly
$\{r_1^2,r_2^2,r_3^2,r_4^2\}$}. (This is the only use of (b).) Place the centre of $R$ at the origin,
with corners $(\pm p,\pm q)$, $pq=|R|/4=\sqrt2/2$, and let $c'=(X,Y)$. Then
$|c'-(\varepsilon p,\eta q)|^2=K-2(\varepsilon pX+\eta qY)$ for $\varepsilon,\eta\in\{\pm1\}$, with
$K=X^2+Y^2+p^2+q^2$. By the British flag theorem the two pairs of opposite corners have the same sum of
squared distances to $c'$, namely $2K$. Among the numbers $r_i^2=1+\gamma^2-2y_i\gamma$ the only split
into two pairs with equal sums is $\{r_1^2,r_4^2\},\{r_2^2,r_3^2\}$, since it needs $y_i+y_j=0$. So
opposite corners carry chords $1,4$ and chords $2,3$, $K=1+\gamma^2$, and the differences within the
two pairs give $\{|pX+qY|,|pX-qY|\}=\{s_3\gamma,s_1\gamma\}$. Hence $\{|pX|,|qY|\}=\{\mu_+,\mu_-\}$ with
$\mu_\pm=(s_3\pm s_1)\gamma/2$. Taking $|pX|=\mu_+$ (the other choice is symmetric) and using
$q^2=1/(2p^2)$ and the AM--GM inequality in $p^2$,
\begin{align*}
1+\gamma^2&=\frac{\mu_+^2}{p^2}+\frac{\mu_-^2}{q^2}+p^2+q^2=\frac{\mu_+^2+\frac12}{p^2}+(1+2\mu_-^2)p^2\\
&\ge2\sqrt{\bigl(\mu_+^2+\tfrac12\bigr)(1+2\mu_-^2)}=\sqrt{\tfrac{\gamma^4}{4}+2\gamma^2+2},
\end{align*}
where the last step uses $\mu_+^2+\mu_-^2=\gamma^2/2$ and $\mu_+^2\mu_-^2=\gamma^4/32$. Squaring gives
$\frac34\gamma^4\ge1$, that is,
\[
\gamma\ge(4/3)^{1/4}\approx1.0746 .
\]
In particular $\gamma>1>s_3$: the centre $c$ lies outside the circumcircle, above the top side, and
$\gamma>y_i$ for every $i$.

\emph{(d) Where $\Gamma_i$ meets $D$.} The function $|z-c|^2$ is strictly convex, and at the vertices of
$D$ it equals $1+\gamma^2-2\gamma y$, which is strictly decreasing in the height $y$. For $i\le3$ the
vertices of the convex polygon $D\cap\{y\ge y_i\}$ are $u_i,u_i'$ and the vertices of $D$ above height
$y_i$, so all its points other than $u_i,u_i'$ lie strictly inside $\Gamma_i$. Since $\gamma>y_i$,
$\Gamma_i\cap\{y\le y_i\}$ is the minor arc of $\Gamma_i$ below chord $i$, of angle $\alpha_i=2\beta_i<\pi$
with $\tan\beta_i=a_i/(\gamma-y_i)$. Hence $\Gamma_i\cap D$ lies in this closed minor arc. For $i=4$
the whole of $D$ lies in $\{y\ge-s_3\}$, so the same argument gives $\Gamma_4\cap D=\{u_4,u_4'\}$. (For
$i=3,4$ only $\gamma>0$ is used.)

\emph{(e) The step angle.} By Lemma~\ref{lem:segment} the $D$-nodes of $C_i$ form a path (an interval
of a $\sigma$-orbit) or a cycle (a whole finite orbit) in the graph $x\sim\sigma^{\pm1}x$, and both ends
of chord $i$ lie on it. A simple path between them (the segment between them in a path, either of the
two arcs in a cycle) moves in one direction. So the $D$-nodes of $C_i$ contain a run
$u_i=x_0,x_1,\dots,x_l=u_i'$ with $x_{j+1}=\sigma^{\varepsilon}x_j$ for one fixed $\varepsilon\in\{\pm1\}$,
and we take $l\ge1$ minimal; here $u_i$ denotes the end of chord $i$ at which the run starts. All $x_j$ lie in $D\cap\Gamma_i$.
\begin{itemize}
\item $i=4$: $x_1\in\Gamma_4\cap D=\{u_4,u_4'\}$ and $x_1\ne u_4$, since $\sigma$ fixes only $c$. So
  $\sigma^{\pm1}u_4=u_4'$, and as $\alpha_4<\pi$ and $\psi\in(-\pi,\pi]$, we get $|\psi|=\alpha_4$.
\item $i=3$: measure angles on $\Gamma_3$ from $u_3$ towards $u_3'$ along the minor arc, so that the arc
  is $[0,\alpha_3]$. (Whether this is clockwise depends only on which end of chord $3$ is $u_3$, not on
  the sign of $\psi$.) Let $\tilde\psi\in[0,2\pi)$ be the angle of the step $x_j\mapsto x_{j+1}$. As
  $x_1\ne x_0$ lies in the arc, $\tilde\psi\in(0,\alpha_3]$. If $x_j$ is at angle $j\tilde\psi<\alpha_3$
  and $(j+1)\tilde\psi>\alpha_3$, then $x_{j+1}$ is at an angle in
  $(\alpha_3,\alpha_3+\tilde\psi)\subset(\alpha_3,2\pi)$ (as $\alpha_3+\tilde\psi\le2\alpha_3<2\pi$), outside
  the arc, which is impossible. So $x_j$
  is at angle $j\tilde\psi$, and the run ends exactly when $l\tilde\psi=\alpha_3$. Since
  $\tilde\psi\le\alpha_3<\pi$ and $\tilde\psi\equiv\pm\psi\pmod{2\pi}$ with $|\psi|\le\pi$, we have
  $\tilde\psi=|\psi|$. Hence $\alpha_3=l\alpha_4$, that is, $\beta_3=l\beta_4$ for an integer $l\ge1$.
\end{itemize}

\emph{(f) $2\beta_4<\beta_3<3\beta_4$ for $\gamma>1$.} Put $T=\tan\beta_4=s_1/(\gamma+s_3)$ and
$U=\tan\beta_3=s_3/(\gamma+s_1)$. Since $T<s_1/s_3=\sqrt2-1<1/\sqrt3$, we have $3\beta_4<\pi/2$, so
$2\beta_4$, $3\beta_4$ and $\beta_3$ lie in $(0,\pi/2)$, where $\tan$ is increasing. The identities
\begin{align*}
\tan3\beta_4-\tan\beta_3&=\frac{(3s_1-s_3)\,\gamma\,(\gamma^2-1)}
  {(\gamma+s_3)\bigl((\gamma+s_3)^2-3s_1^2\bigr)(\gamma+s_1)},\\
\tan\beta_3-\tan2\beta_4&=\frac{(s_3-2s_1)\gamma^2+\frac{\sqrt2}{2}\gamma+s_1}
  {(\gamma+s_1)\bigl((\gamma+s_3)^2-s_1^2\bigr)}
\end{align*}
hold exactly (\S\ref{ssec:octchecks}). Here $3s_1-s_3\approx0.2242>0$ (its minimal polynomial is
$2X^4-20X^2+1$), $s_3-2s_1\approx0.1585>0$, and the denominators are positive for $\gamma>0$ because
$s_3^2-3s_1^2=\sqrt2-1>0$. So for $\gamma>1$ we get $2\beta_4<\beta_3<3\beta_4$. By (c) $\gamma>1$, and
(e) gives $2<l<3$, a contradiction.

\begin{remark}[What the distance condition is for]\label{rem:near}
Steps (d) and (e) use only $\gamma>0$ and force $\beta_3/\beta_4\in\Z$. The first identity in (f) gives
$\beta_3>3\beta_4$ for $0<\gamma<1$ and $\beta_3=3\beta_4$ at $\gamma=1$. Numerically,
$\beta_3/\beta_4\in(3,3.086)$ on $(0,1)$ (maximum $\approx3.0851$ near $\gamma\approx0.36$; the ratio tends
to $3$ as $\gamma\to0$). For $\gamma>1$, (f) proves $2<\beta_3/\beta_4<3$; numerically the ratio decreases
from $3$ towards its limit $s_3/s_1=1+\sqrt2$ as $\gamma\to\infty$, so the lower bound $1+\sqrt2$ is
also only a numerical observation (not used). So the step argument alone
leaves only the single point $\gamma=1$, where $c$ is the midpoint of the arc of the circumcircle over
the top side, and (c) removes exactly this point, with margin $(4/3)^{1/4}-1\approx0.075$. (Without (c),
excluding $(0,1)$ would also need the inequality $\beta_3<4\beta_4$, which we have checked only
numerically; with (c) it is not needed.) At $\gamma=1$ every chord passes the step test: by the
inscribed angle theorem $\beta_1=7\pi/16$, $\beta_2=5\pi/16$, $\beta_3=3\pi/16$, $\beta_4=\pi/16$, so every
$\alpha_i$ is a multiple of $\alpha_4=\pi/8$. So at $\gamma=1$ the integrality test of (e) passes on
every chord, and in our argument the distance condition is needed to exclude this point.
\end{remark}

\subsection{Glide reflections}

Let $\sigma=T_t\circ\rho_\ell$ with $t\parallel\ell$, $t\ne0$. In coordinates with $s$ along $\ell$ and
height $y$ across $\ell$, and with axis $y=c_0$, we have $s(\sigma^ju)=s(u)+jt$, and the height
alternates between $y(u)$ and $2c_0-y(u)$. So within one component, two corners at the same height
$\ne c_0$ differ in $s$ by an even multiple of $t$, corners at heights $y$ and $2c_0-y\ne y$ by an odd
multiple, and corners on the axis by any multiple; all $D$-nodes lie on at most two lines parallel to
$\ell$. Such a line (a \emph{level}) holds at most two vertices, so $k\in\{2,4\}$, and $k=4$ needs two
two-vertex levels $M\ne M'$ mirrored in $\ell$. All $s$-differences are nonzero integer multiples of
the one vector $t$, hence pairwise commensurable.

\emph{$k=4$ does not occur.} A two-vertex level is symmetric about the symmetry axis of $D$
perpendicular to $\ell$, so its vertices are at $s=\pm a$; with $\pm b$ on $M'$, $2a/t$ is even and
$(a-b)/t$ is odd, so $a/t,b/t\in\Z$, $a\ne b$ and $a/b\in\Q$. The half-widths of two-vertex levels are
$s_1,s_3$ ($\ell$ parallel to a side) or $\sqrt2/2,1$ ($\ell$ parallel to the other chord class), with
irrational ratios $1+\sqrt2$ and $\sqrt2$. So every component with corners has $k=2$, and there are four
pairs.

\emph{$\ell$ parallel to no chord.} Every level holds one vertex, so every pair is mirrored in $\ell$.
The eight distinct heights are then symmetric about $c_0$ and also about $0$ ($D$ is centrally
symmetric), so $c_0=0$ and the partner of $u$ is $-u$. So $2s(u)/t$ is an odd integer for four vertices
from different antipodal pairs, with $s$-values $\cos x$, $\cos(x+\pi/4)$, $\cos(x+\pi/2)$,
$\cos(x+3\pi/4)$ for some $x$. Then $-\tan x=\cos(x+\pi/2)/\cos x\in\Q$ and
$(1-\tan x)/\sqrt2=\cos(x+\pi/4)/\cos x\in\Q$, so $\tan x=1$ and $\cos(x+\pi/4)=0$, which is not an
odd multiple of $t/2$.

\emph{$\ell$ parallel to a side.} The levels are $y=\pm s_3$ with half-width $s_1$ and $y=\pm s_1$ with
half-width $s_3$. A pair has $s$-difference $2s_1$ or $0$ (both ends on levels of half-width $s_1$),
$2s_3$ or $0$ (both on levels of half-width $s_3$), or $s_3\pm s_1$ (one of each). The value $0$ is
excluded, and $s_1$, $s_3$, $s_3-s_1$, $s_3+s_1$ are pairwise incommensurable, so all four differences
lie in one class. The class $\Q s_1$ leaves the vertices of half-width $s_3$ unpaired, and $\Q s_3$ the
others. The classes $\Q(s_3\pm s_1)$ need every pair to be mirrored between a level of half-width $s_1$
and one of half-width $s_3$; then the set of levels is symmetric about $c_0$, so $c_0=0$, which mirrors
$y=s_3$ to $y=-s_3$, of the same half-width.

\emph{$\ell$ parallel to the other chord class.} Take the vertices at angles $k\pi/4$; the levels are
$y=\pm1$ with the single vertex $(0,\pm1)$, $y=\pm\sqrt2/2$ with $x=\pm\sqrt2/2$, and $y=0$ with
$x=\pm1$. The possible nonzero differences are $\sqrt2/2$ or $1$ from $(0,\pm1)$; $2$, $1\pm\sqrt2/2$, $1$
from level $0$; and $\sqrt2$, $\sqrt2/2$, $1\pm\sqrt2/2$ from the levels $\pm\sqrt2/2$. They fall into
the pairwise incommensurable classes $\Q$, $\Q\sqrt2$, $\Q(1+\sqrt2/2)$, $\Q(1-\sqrt2/2)$. The vertices
$(0,\pm1)$ need $\Q$ or $\Q\sqrt2$; the class $\Q$ leaves the vertices at height $\pm\sqrt2/2$ unpaired,
and $\Q\sqrt2$ leaves $(\pm1,0)$ unpaired.

All kinds of $\sigma$ are impossible, which proves Theorem~\ref{thm:oct} for polygonal pieces.

\subsection{Curved pieces (informal)}\label{ssec:octcurved}
\begin{remark}[Curved pieces; a sketch, not a proof]\label{rem:octcurved}
Let the pieces be as in Remark~\ref{rem:curved}. There a side point can be a node at which one piece is
not singular, so ``every piece present at a node is singular'' fails; it is not used here. The proof
above uses only the following facts:
(i) each piece gives at most one link at a node;
(ii) the weight of a node is the sum of its link angles, and \eqref{eq:balance} holds;
(iii) every corner of $D$ and of $R$ is a node whose weight is the corner angle;
(iv) all other weights lie in $\{0,\pi,2\pi\}$;
(v) $D$-nodes are points of $D$, and Lemma~\ref{lem:sym} holds.
Lemma~\ref{lem:parity} uses (ii)--(iv), Lemma~\ref{lem:segment} uses (i), and the case analysis uses
only the positions of nodes, (v) and the two lemmas. So Theorem~\ref{thm:oct} would extend to curved
pieces once (i)--(v) are proved for them. Remark~\ref{rem:curved} argues (i)--(v) only informally and
lists what is missing; we do not claim the curved case.
\end{remark}

\subsection{Computer checks}\label{ssec:octchecks}
\emph{Where the scripts are.} Every check below is a script with a saved output in the supplementary
directory \texttt{problem2/}: \texttt{code/} holds the scripts written with the proof, and
\texttt{review/} and \texttt{review2/} hold scripts written independently by two review passes (they
do not import \texttt{code/}). All run with Python~3.12 and \texttt{sympy}.

\emph{Exact.} \texttt{code/oct\_rotation\_exact.py} verifies the formula for $r_i^2$ and the minimum
in (c) symbolically, which gives $\gamma^4\ge4/3$, and proves the two inequalities of (f) for
$\gamma\ge(4/3)^{1/4}$ by exact real-root isolation of the norms over $\Q$ of the cleared numerators.
The two identities in (f), with the closed forms of their coefficients, were verified exactly (every
coefficient of the difference reduces to $0$ over $\Q(s_1,s_3)$) by \texttt{review/r2\_independent.py}
and \texttt{review2/ref2\_rotation.py}, which also give the minimal polynomial of $3s_1-s_3$. The
irrationality of every ratio used in the translation and glide cases (all of degree $2$) was checked by
\texttt{review/glide\_G0\_and\_ratios.py} and \texttt{review2/ref2\_glide.py}, and that of the ratios in
Proposition~\ref{prop:16} (degrees $2$ and $4$) by \texttt{review2/ref2\_glide.py}. An exhaustive search
(\texttt{code/glide\_translation\_exact.py}) over all chord directions and glide axes (on a level,
midway between two levels, or neither), with rationality decided by minimal polynomials, finds no
admissible pairing for $n=8$ (and none for $n=6$), while it does find admissible configurations for the
controls $n=3$ and $n=4$, where two-piece dissections into a rectangle exist. The independent search
\texttt{review2/ref2\_glide.py}, with exact coordinates in $\Q(\zeta_{2n})$, finds none for
$n=6,8,12,16$ and finds configurations in three controls (the square, the hexagon with corners grouped
in pairs instead of triples, and the octagon without any grouping).

\emph{Numerical only, not used in the proof.} \texttt{code/oct\_rotation\_numeric.py} (floating point):
the mismatch in the distance condition, minimized over rectangles by a pattern search from $300$
starts, is $5.8\cdot10^{-3}$ at $\gamma=1.07$ and below $10^{-6}$ from $\gamma=1.0746$ on; sampling
$20000$ points of each $\Gamma_i$ at $\gamma=1.2,2,10$ agrees with (d); $\beta_3/\beta_4$ on
$[(4/3)^{1/4},10^4]$ lies in $[2.4143,2.9865]$; and the orbit of $u_3$ in steps of $\pm\alpha_4$, for
$2001$ values of $\gamma\in[1.0746,11.07]$, never reaches $u_3'$ inside $D$. The review scripts go
further. \texttt{review/r2\_independent.py} reproduces the threshold to $15$ digits by bisection
($1.074569931823541$ against $(4/3)^{1/4}=1.074569931823542$), and, stepping $u_3$ by $\pm\alpha_4$ for
$10^4$ values of $\gamma\in[0.02,10.02]$, below the threshold as well, reaches $u_3'$ inside $D$ only
at $\gamma=1$. \texttt{review2/ref2\_rotation.py} finds the same for $20001$ values of
$\gamma\in[0.005,10.005]$, samples $3.4\cdot10^6$ points for (d) with no violation, and tabulates the
ratios in Remark~\ref{rem:near}. For directions parallel to no chord,
\texttt{review/glide\_G0\_and\_ratios.py} ($3000$ random directions) and \texttt{review2/ref2\_glide.py}
($5000$) find that the only perfect matching of the vertices compatible with a glide is the antipodal
one.

\begin{corollary}\label{cor:all}
For every $n\ge5$ the regular $n$-gon has no two-piece dissection into a rectangle with pieces of the
class of \S\ref{sec:setting} (polygonal pieces; not necessarily connected, pinch points and flipping
allowed). Hence, for dissections into such pieces, $r(n)\ge3$ for all $n\ge5$, $r(6)=3$, and, since
$r(8)\le4$ \cite[Table~1]{ST}, $r(8)\in\{3,4\}$.
\end{corollary}

\begin{proof}
If $m=n/\gcd(n,4)\ge5$, this is Corollary~\ref{cor:m5}; the remaining $n\ge5$ are $n=6$
(Theorem~\ref{thm:main}), $n=8$ (Theorem~\ref{thm:oct}), $n=12$ (Proposition~\ref{prop:12}) and $n=16$
(Proposition~\ref{prop:16}). Finally $r(6)\le3$ \cite{ST}.
\end{proof}

The Sloane--Theobald definition of $r(n)$ also allows curved cuts; for those, Corollary~\ref{cor:all}
is not proved here (Remarks~\ref{rem:curved} and~\ref{rem:octcurved}). Of the ingredients, the cases
$n=6$ and $n=8$ (Theorems~\ref{thm:main} and~\ref{thm:oct}, polygonal pieces) are formally verified in Lean; for the other $n$
Lemmas~\ref{lem:local}--\ref{lem:sym} are used with their paper proofs.

\section{Open questions}
\begin{itemize}
\item The exact value of $r(n)$ beyond $n=3,4,6$. For instance, for polygonal pieces, $r(5)$, $r(8)$
  and $r(10)$ lie in $\{3,4\}$, by Corollary~\ref{cor:all} and \cite[Table~1]{ST}.
\item Curved pieces: a proof for piecewise-$C^1$ pieces along the lines of Remarks~\ref{rem:curved}
  and~\ref{rem:octcurved}, and then pieces with infinitely many corners or wild boundaries.
\item Extending the Lean formalization to curved pieces (\S\ref{sec:curved}), to
  the other $n$ of \S\ref{sec:ngon} and to Appendix~\ref{app}, and proving there that every polygonal
  region is a finite union of convex polygons.
\end{itemize}

\appendix
\section{The counting route for pieces with connected interior}\label{app}

This appendix gives an independent proof for pieces with connected interior, which also covers $n=8$.
Here a \emph{piece} is a compact set that is the closure of a connected open set, with boundary a
finite union of segments; $H$ is a regular hexagon and $R$ a rectangle of the same area, and a
two-piece dissection is given by pieces $K_1,K_2$ and isometries $\lambda_i,\mu_i$ with
$H=\lambda_1K_1\cup\lambda_2K_2$ and $R=\mu_1K_1\cup\mu_2K_2$, interiors disjoint in each.

\subsection{Topology}

\begin{lemmaA}[Cut lemma]\label{lemA:cut}
Let $D$ be a convex polygon and $D=A\cup B$ with pieces $A,B$ with disjoint interiors. Then either
(i) $\partial D\subset A$ or $\partial D\subset B$; or (ii) $A$ and $B$ are closed topological disks and
$\Gamma:=A\cap B$ is a simple polygonal arc with distinct endpoints $x,y\in\partial D$ and relative
interior in $\interior D$; then $\partial A=\Gamma\cup\alpha$, $\partial B=\Gamma\cup\alpha'$, where
$\alpha,\alpha'$ are the two arcs of $\partial D$ between $x$ and $y$.
\end{lemmaA}

\begin{proof}
$\Gamma=\partial A\cap\partial B$ is a finite union of segments and $\interior D\setminus\Gamma=
\interior A\sqcup\interior B$ has two components. Let $\Gamma_0$ be the closure of
$\Gamma\cap\interior D$ and $G=\partial D\cup\Gamma_0$, a finite plane graph. By convexity a segment of
$\Gamma_0$ meets $\partial D$ only at endpoints (a segment in $D$ touching $\partial D$ at a relative
interior point lies in a supporting line). The faces of $G$ are the unbounded face, $\interior A$ and
$\interior B$, so $F=3$. Every edge of $\Gamma_0$ has $\interior A$ on one side and $\interior B$ on the
other (otherwise its points would be interior to one piece), so every vertex of $\Gamma_0$ in
$\interior D$ has even degree. By Euler's formula the cycle rank of $G$ is $F-1=2$; contracting
$\partial D$ to a vertex $o$ leaves an even graph of cycle rank $1$, i.e.\ a single simple cycle (plus
possibly $o$ isolated). If $o$ is not on the cycle, or the cycle meets $\partial D$ in one point, then one
piece is the inside of a closed curve and the other contains $\partial D$: case (i). Otherwise $\Gamma_0$
is a simple arc from $x$ to $y\neq x$, and the Jordan curve theorem gives case (ii).
\end{proof}

\begin{lemmaA}[Convex hull]\label{lemA:hull}
Case (i) of Lemma~\ref{lemA:cut} cannot occur, in $H$ or in $R$.
\end{lemmaA}

\begin{proof}
If $\partial H\subset K_1$ (in $H$), then $\mu_1\lambda_1^{-1}$ maps $H=\operatorname{conv}\partial H$ into
the convex set $R$ of the same area, so $H\cong R$. Symmetrically for $R$.
\end{proof}

So both pieces are disks, separated in $H$ by a simple arc $\Gamma$ from $x$ to $y$ and in $R$ by a
simple arc $\Gamma'$ from $x'$ to $y'$ (in general not the image of $\Gamma$).

\subsection{Local angles}

\begin{lemmaA}\label{lemA:local}
Let $D\in\{H,R\}$ with pieces $A,B$ and cut arc $\Gamma$ from $x$ to $y$.
(a) Every corner of a piece lies at a corner of $D$, at $x$ or $y$, or at a bend of $\Gamma$.
(b) At $p\in D$, the angles of the pieces having $p$ on their boundary add up to $\omega(p)$ ($2\pi$,
$\pi$, or the corner angle).
(c) Each piece contributes at most one corner at $p$.
(d) At a corner of $D$ other than $x,y$ exactly one piece is present; at $x$, $y$ and at bends both pieces
have a corner.
(e) There are no T-junctions: wherever some piece has a corner, every piece present has a corner.
\end{lemmaA}

\begin{proof}
(b) The sectors at $p$ tile the germ of $D$. (a), (d) follow from $\partial A=\Gamma\cup\alpha$ and (b).
(c) $\partial A$ is a Jordan curve. (e) In $\interior D$ the two angles sum to $2\pi$, on a side to $\pi$
(an angle $\pi$ would force the other to be $0$), and at a corner both are $<\pi$.
\end{proof}

\subsection{The diagram}
The $H$-nodes are the corners of $H$, $x$, $y$ and the bends of $\Gamma$; the $R$-nodes are the corners of
$R$, $x'$, $y'$ and the bends of $\Gamma'$; each corner of a piece gives a link from its position in $H$ to
its position in $R$. By Lemma~\ref{lemA:local}, for each component $C$
\begin{equation*}\tag{A.1}\label{eq:A1}
\sum_{H\text{-nodes in }C}\omega=\sum_{\text{links in }C}\text{angle}=\sum_{R\text{-nodes in }C}\omega,
\end{equation*}
and every node has degree $1$ or $2$. The degree-$1$ nodes are exactly the \emph{free} corners (corners
of $H$ other than $x,y$; corners of $R$ other than $x',y'$). So every component is a path or a cycle,
whose path ends are free corners, and nodes alternate between $H$ and $R$. With the defect
$\delta=2\pi-\omega$ (bend $0$; corner of $H$ $4\pi/3$; corner of $R$ $3\pi/2$; cut endpoint on a side
$\pi$), \eqref{eq:A1} reads
\begin{equation*}\tag{A.2}\label{eq:A2}
\sum_{H\text{-nodes}}\delta-\sum_{R\text{-nodes}}\delta=2\pi(h_C-r_C),
\end{equation*}
where $h_C-r_C$ is $+1$ for a path with both ends in $H$, $-1$ with both ends in $R$, and $0$ otherwise.

\begin{lemmaA}[Mod $3$]\label{lemA:mod3}
Every component contains a number of corners of $H$ divisible by $3$.
\end{lemmaA}

\begin{proof}
All defects except those of corners of $H$, and the right side of \eqref{eq:A2}, lie in $(\pi/2)\Z$; so
$k\cdot4\pi/3\in(\pi/2)\Z$ and $3\mid k$.
\end{proof}

\begin{theoremA}
A regular hexagon cannot be dissected into two pieces with connected interior that can be rearranged,
reflections allowed, into a rectangle.
\end{theoremA}

\begin{proof}
A component with $k\ge1$ hexagon corners has $k\ge3$, at most two of them free, so it contains one of
$x,y$ as a hexagon corner. Hence $k=6$ is impossible, and the corners fall into two components
$C_1\ni x$, $C_2\ni y$, each a path with three corners whose two ends are free hexagon corners; $x,y$
are both corners of $H$. In $C_1$, $\sum_H\delta=4\pi$, so \eqref{eq:A2} gives $\sum_R\delta=2\pi$; the
$R$-nodes of $C_1$ have degree $2$ and are bends ($0$) or among $x',y'$ ($\pi$ or $3\pi/2$), so both $x'$
and $y'$ lie in $C_1$ on sides of $R$. Then $C_2$ has $R$-defect sum $0\neq2\pi$.
\end{proof}

\subsection{Curved cuts}\label{app:curved}
This subsection is a sketch at the level of Remark~\ref{rem:curved}, not a proof. For piecewise-$C^1$
pieces (assuming the cut meets $\partial D$ in finitely many points) the lemmas above should hold, with
one new node type: a cut endpoint on a side with angles $(0,\pi)$, where only the cusp
piece has a link. With weights defined as sums of link angles (DKU's convention) this node has
$\omega=0$, $\delta=2\pi\in(\pi/2)\Z$, and degree $1$. Granting the curvilinear local structure,
Lemma~\ref{lemA:mod3} and the proof of Theorem~A go through unchanged.

\subsection{Regular polygons}
\begin{corollaryA}
For $n\ge5$ the regular $n$-gon has no two-piece dissection into a rectangle with pieces with connected
interior.
\end{corollaryA}

\begin{proof}
The corner defect is $(n+2)\pi/n$, so $n\mid4k$, i.e.\ $m\mid k$. Each component holds at most two free
corners, every other corner in it is $x$ or $y$, so $k\le4$ and in total at most two corners are cut
corners. If $m\ge5$ this is impossible; $n=6$ is Theorem~A. For $n=12$, each component with corners uses
a cut corner, so at most $6<12$ corners are covered; for $n=16$, $k=4$ uses both cut corners, so at most
$4<16$. For $n=8$ work in units of $\pi/4$: the defects are $5$ (octagon corner), $4$ (side point), $6$
(corner of $R$), $4$ (side point of $R$), and $2\pi=8$. A component with corners but without $x,y$ has
$k=2$, both ends free octagon corners, $H$-defect sum $10$, hence $R$-defect sum $2$, which is impossible.
So at most two components carry corners, each with $k\le4$, hence both with $k=4$, needing four cut
corners; only two exist.
\end{proof}

\subsection*{Acknowledgments}
This work was carried out with the AI system Claude (Anthropic), which proposed and wrote most of the argument. The author takes full responsibility for the content. The question was posed by Sloane and Theobald \cite{ST} and by Ed Pegg.

\end{document}